\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amssymb}
\usepackage[width=150mm,height=229mm,centering,headsep=6mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfauthor={Birkan Emrem},
  pdftitle={Sharp comparison for noisy trees: stability of stochastic operators and reliable computation},
  pdfsubject={Stochastic operators and noisy formulas}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\diam}{\operatorname{diam}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    \footnotesize\MakeUppercase{\authors}\\[2pt]
    Leibniz Supercomputing Centre (LRZ)\\
    Garching, Germany
  \end{center}%
}
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\T}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\crit}{\varepsilon_*}

\begin{document}
\title[Sharp comparison for noisy trees]{Sharp comparison for noisy trees:\\ stability of stochastic operators\\ and reliable computation}
\author{Birkan Emrem}
\address{Leibniz Supercomputing Centre, Garching, Germany}
\email{Birkan.Emrem@lrz.de}
\date{27 December 2026}
\begin{abstract}
Consider a complete $k$-ary tree of stochastic gates with all leaves at
depth $h$, independent inputs at each gate, $m$ output symbols and a
common lower bound on every transition probability. For
$k\ge2$ and $m\ge3$ we find a single rule that is optimal at every depth.
It takes the sign of a sum of three-valued votes. Every pair of output
laws produced by changing the leaf laws is a common stochastic image
of the pair produced by this rule. We derive the sharp entry bound for
global stability of degree-$k$ stochastic operators, including equality.
In degree two this resolves Ganikhodjaev's problem in all finite
dimensions, with a separate argument for two symbols. At criticality the
maximal diameter decays as the inverse square root of depth and the
worst fixed-point displacement has a cube-root law. For formulas with
independent symmetric gate errors we determine the exact threshold for
universal computation on the conventional noise range. It strictly exceeds
the plurality benchmark of Tan, Ho and Chuang. When a gate always gives
a uniformly chosen wrong answer, reliability is possible exactly for
$k\ge m$. A six-gate example shows why the comparison fails for circuits
with shared outputs.
\end{abstract}
\maketitle
\vspace{-9pt}

\section{Introduction}\label{sec:intro}

How much can the root of a noisy tree remember about its leaves?
Two apparently different questions depend on the answer. In the
iteration of a polynomial stochastic operator, one asks whether the
initial law is eventually forgotten. In reliable computation, one
asks whether a formula can retain enough information about its inputs
to compute an arbitrary function. For both problems the extremal
object turns out to be a pair of probability laws on three symbols.

\subsection{The stability problem}
Write $[m]=\{1,\ldots,m\}$ and let $\Delta_m$ denote the probability
simplex on $[m]$. A table $P$ assigns a probability row
$P_{\boldsymbol i}$ to each ordered tuple $\boldsymbol i\in[m]^k$.
It defines a gate and a diagonal map by
\begin{equation}\label{eq:gate}
 G_P(x_1,\ldots,x_k)=\sum_{\boldsymbol i\in[m]^k}
 P_{\boldsymbol i}\prod_{\nu=1}^k x_\nu(i_\nu),
 \qquad Q_P(x)=G_P(x,\ldots,x).
\end{equation}
All probability vectors are rows. We assume no symmetry of $P$.
We call $Q_P$ globally stable if it has exactly one fixed law and
every orbit converges to that law. Regularity only asks that every
orbit converge. Our sharp guarantees hold for both properties.

For $k=2$, Saburov and Saburov \cite[p.~932]{SS} ask for the smallest
$\gamma_m$ such that $P_{ij}(s)>\gamma_m$ for every $i,j,s$ implies
global stability. They trace the problem to the 1988 work of
Ganikhodjaev and Sarymsakov, report the bound $1/(2m)$, and treat
special doubly stochastic classes. The regularity version for $m\ge3$
is Problem~12 of \cite{GR} and Problem~2.29 of \cite{GMR}.

\begin{theorem}[Quadratic threshold]\label{th:main}
For every $m\ge2$ the least constants in the quadratic problem are
\begin{equation}\label{eq:gamma}
 \boxed{\displaystyle
 \gamma_2=\frac{3-\sqrt7}{4},\qquad
 \gamma_m=\frac{1-1/\sqrt{m+1}}{2m}\quad(m\ge3).}
\end{equation}
If every entry is at least $\gamma_m$, convergence to the unique
fixed law is uniform over the initial law. For each
$0<\lambda<\gamma_m$ a symmetric table with smallest entry $\lambda$
has an orbit of least period two. For $m\ge3$ another such table has
distinct fixed laws.
\end{theorem}

For example, the sharp entry bound on three symbols is $1/12$.
An important feature of equality is that some individual steps
expand total variation. The proof controls compositions of arbitrary
length.

\subsection{A comparison at each depth}
A table has floor $\lambda$ if every entry is at least $\lambda$.
Necessarily $0\le\lambda\le1/m$. Put $a=1-m\lambda$. For $a>0$ the
floor condition is equivalent to
\begin{equation}\label{eq:reset}
 P_{\boldsymbol i}=\lambda\one+aR_{\boldsymbol i},
 \qquad R_{\boldsymbol i}\in\Delta_m,
\end{equation}
where $\one$ is the all-ones vector. Thus with probability $1-a$ the
gate draws an independent uniform output, and otherwise it uses the
residual table $R$.

Evaluate a complete $k$-ary tree twice with the same tables and
arbitrary leaf laws in each evaluation. The children at a vertex
have product law. The tables may differ between vertices. A pair
$(x,y)$ is a \emph{stochastic image} of $(p,q)$ if $x=pK$ and $y=qK$
for the same row-stochastic matrix $K$. Write
$\TV(x,y)=\tfrac12\sum_j|x_j-y_j|$.

On the ordered symbols $+, -, 0$, let
\[
 P^\pm(A,D)=\big((A\pm D)/2,(A\mp D)/2,1-A\big)
 \qquad (|D|\le A\le1).
\]
Treat these symbols as the numbers $1,-1,0$. Let $S$ be the sum of
$k$ independent draws from $P^+(A,D)$, and define
\begin{equation}\label{eq:GJ}
 G(A,D)=\Prob(S\ne0),\qquad J(A,D)=\E\sgn S,
 \qquad \sgn 0=0.
\end{equation}
The parameters $A,D$ are the active mass and the mean of one vote.
Define $(A_0,D_0)=(1,1)$ and
\begin{equation}\label{eq:rec}
 (A_{h+1},D_{h+1})=\T(A_h,D_h),\qquad
 \T(A,D)=\big(2\lambda+aG(A,D),\,aJ(A,D)\big).
\end{equation}

\begin{theorem}[Finite-depth comparison]\label{th:depth}
Let $k\ge2$, $m\ge3$ and $0<\lambda<1/m$. Every pair of root laws
at depth $h$ is a stochastic image of
$(P^+(A_h,D_h),P^-(A_h,D_h))$. Both $D_h$ and $D_h/A_h$ are
nonincreasing. The maximum root TV distance is $D_h$. In fact,
\begin{equation}\label{eq:stationarydiam}
 \max_{P\text{ with floor }\lambda}
       \diam_{\TV} Q_P^h(\Delta_m)=D_h .
\end{equation}
One symmetric table attains the maximum simultaneously for all $h$.
\end{theorem}

The table designates two physical symbols as $+$ and $-$ and treats
every other symbol as neutral. Its residual output is the sign of the
sum, using one fixed neutral symbol on a tie. The two leaf assignments
are all plus and all minus. Grouping the neutral outputs yields exactly
the two displayed laws. This comparison therefore implies optimality
for every binary decision problem in the sense of Blackwell \cite{B}.

\subsection{One transition for two applications}
At balance define
\begin{equation}\label{eq:balanced}
 g(x)=G(x,0),\qquad L(x)=\frac{\E_{x,0}|S|}{x},\qquad
 B(x)=xL(x)-g(x),\qquad L(0)=k .
\end{equation}
For $m\ge3$ write $x_*$ for the unique solution in $(0,1)$ of
\begin{equation}\label{eq:criticalroot}
 m B(x_*)=2\big(L(x_*)-1\big).
\end{equation}
Existence and uniqueness are proved in Section~\ref{sec:transition}.
For fixed $m,k$ put
\begin{equation}\label{eq:threshold}
 a_*=\frac{1}{L(x_*)},\qquad
 \lambda_*=\frac{1-a_*}{m},\qquad
 \crit=(m-1)\lambda_* .
\end{equation}

\begin{theorem}[Polynomial stability]\label{th:poly}
Let $k\ge2$ and $m\ge3$. All tables with floor $\lambda$ give globally
stable maps $Q_P$ if and only if $\lambda\ge\lambda_*$. In this case
$D_h\to0$, uniformly bounding the distance to the fixed law for
every table and initial law. For $0<\lambda<\lambda_*$ there are
symmetric tables with two distinct fixed laws, and symmetric tables
with a two-cycle. At $\lambda=\lambda_*$ there is an explicit
$\kappa>0$ such that $D_h\sim(2\kappa h)^{-1/2}$.
\end{theorem}

In a noisy formula, each internal vertex computes a deterministic
function of at most $k$ symbols. With probability $\eps$ it replaces
the intended output by a uniformly chosen different symbol. These
errors are independent at all vertices. Primary variables can occur
many times, and constants are allowed. Each noisy output is used at
most once. The function at each vertex can be chosen freely.
We require one physical output $Z$. Say that universal computation is
\emph{reliable} if there is an $\eta>0$ depending only on $m,k,\eps$
such that for every $n$ and $f:[m]^n\to[m]$ some finite formula satisfies
\begin{equation}\label{eq:success}
 \Prob(Z=f(x)\mid x)\ge 1/m+\eta\qquad\text{for all }x\in[m]^n .
\end{equation}
There is no bound on formula size. All probability statements about
a computation are conditional on its input assignment.

\begin{theorem}[Reliable formulas]\label{th:formula}
For $k\ge2$, $m\ge3$ and $0\le\eps\le(m-1)/m$, universal computation
is reliable exactly when $\eps<\crit$. In that range one can also
ensure, uniformly in $n,f,x$, a strictly positive gap between the
probability of the correct label and that of every other label.
\end{theorem}

The direction of the inequalities in the two applications is reversed.
Stability needs forgetting. Reliability needs a signal that can be
restored after each logical operation. Below the uniform-output point
the physical gate has exactly the form \eqref{eq:reset} with
$\lambda=\eps/(m-1)$ and deterministic residual table.

\begin{table}[htbp]
\caption{Gate error probabilities. The last column is the boundary in
Theorem~\ref{th:formula}. The preceding column is the local plurality
benchmark in Section~\ref{sec:plurality}. Values are rounded.}
\label{tab:values}
\centering\small
\begin{tabular}{@{}rrrrr@{}}\hline
Symbols $m$ & Inputs $k$ & $x_*$ & Plurality & $\crit$\\\hline
3 & 2 & 0.666667 & 0.000000 & 0.166667\\
3 & 3 & 0.726396 & 0.166667 & 0.253176\\
3 & 4 & 0.723137 & 0.238095 & 0.306962\\
3 & 5 & 0.732465 & 0.266667 & 0.344617\\
5 & 5 & 0.557000 & 0.302488 & 0.458811\\
7 & 3 & 0.500000 & 0.107143 & 0.400000\\
7 & 7 & 0.444303 & 0.370289 & 0.580277\\\hline
\end{tabular}
\end{table}

\subsection{Relation to earlier work}
The sign update has predecessors. In the three-state opinion model of
Crokidakis \cite[eqs.~(1), (9)]{C}, the probability of independence is
$q$ and the neutral fraction of independent choices is $g_0$. With
$q=m\lambda$ and $g_0=(m-2)/m$, the reported critical curve becomes
\[
 q_c(g_0)=\tfrac12\left(1-\sqrt{(1-g_0)/(3-g_0)}\right)=m\gamma_m
 \qquad(m\ge3).
\]
The agreement concerns the sign update and its stationary transition.
The finite population process has different sampling conventions.
Tan, Ho and Chuang \cite[Sec.~IV]{THC} use the ternary two-input
rule for error signaling and obtain a Boolean computation result up
to error $1/6$. The classical binary formula constant \cite{U}
also occurs in \eqref{eq:gamma}.

The static comparison of pairs under simultaneous constraints on
total variation and likelihood ratios is closely related to Ghazi
and Issa \cite[proof of Theorem~4]{GI}. We need closure under products
followed by an arbitrary admissible table. A key point is that the
next likelihood contrast need only be controlled along a particular
trajectory. Section~\ref{sec:comparison} proves this without assuming
that every starting pair has decreasing contrast.

Multiple fixed points for positive tables and sufficient stability
conditions for special classes are known \cite{SY,SS}. For related
contraction estimates and polynomial operators see \cite{FT,S}.
Our threshold concerns all rows satisfying one numerical entry bound.
It also applies to uniform teleportation in multilinear PageRank
\cite{GLY}. We give a sharp perturbation result in
Section~\ref{sec:sensitivity}.

For Boolean formulas, see Unger \cite{U} for two-input gates and
Evans and Schulman \cite{ES} for odd fan-in. For larger alphabets,
Tan, Ho and Chuang \cite[Lemmas~8 and 15, Sec.~V]{THC} establish
achievability at fan-in three for prime alphabets below a
plurality benchmark and conjecture achievability up to the
corresponding benchmark for all odd fan-ins and prime alphabets.
Section~\ref{sec:plurality} proves a strict inequality for every
$m\ge3$. This answers the existence question for arbitrary
deterministic gate tables under \eqref{eq:success}. We impose neither
primality nor a symmetric encoding of the logical values.
The result makes no assertion about a prescribed restricted gate basis.

The model changes above the uniform-output point. Section~\ref{sec:high}
treats this second range and proves a sharp result at error one.
Section~\ref{sec:reuse} exhibits the obstruction to applying the tree
comparison under unrestricted reuse. Bounds on noisy circuits via
information contraction address a different setting \cite{PW,DL}.

\section{Comparison of root laws}\label{sec:comparison}

The argument has two parts. First we describe a class of pairs by
two inequalities. Then we optimize both inequalities using the same
test on a product space. Throughout Sections~\ref{sec:comparison}--\ref{sec:sensitivity}
assume $k\ge2$, $m\ge3$ and $0<\lambda<1/m$, unless otherwise indicated.

\subsection{Two inequalities and a common kernel}
For probability laws $x,y$ on a common finite set define
\[
 w=(x+y)/2,\qquad z=(x-y)/2,\qquad
 \beta(x,y)=\max_{j:w_j>0}|z_j|/w_j.
\]
We call $\beta$ the likelihood contrast. Both it and $\TV(x,y)$
can only decrease under a common stochastic matrix. For the former
this follows by summing $|z_j|\le\beta w_j$ against each column.
For the latter use $\TV(x,y)=\sum_j|z_j|$.

\begin{lemma}\label{lem:kernel}
Let $0<D\le A\le1$ and $b=D/A$. The pair $(x,y)$ is a stochastic
image of $(P^+(A,D),P^-(A,D))$ if and only if
\begin{equation}\label{eq:tests}
 d:=\TV(x,y)\le D,\qquad |z_j|\le b w_j \quad\text{for all }j.
\end{equation}
\end{lemma}
\begin{proof}
Necessity follows from the preceding observations. For sufficiency,
$w-|z|/b$ is nonnegative with mass $1-d/b$. Normalize it to a
probability law $N$, choosing any law if this mass is zero. With
$z^\pm_j=\max\{\pm z_j,0\}$, set
\[
 K_+=2z^+/D+(1-d/D)N,\qquad
 K_-=2z^-/D+(1-d/D)N,\qquad K_0=N.
\]
Since $\sum z^+_j=\sum z^-_j=d/2$, these are probability rows.
The resulting half-difference is $z$ and the midpoint is
$|z|/b+(1-d/b)N=w$.
\end{proof}

We prove the comparison in a slightly more general form to cover a
change in the table. Give corresponding rows in the two evaluations
the same floor $\lambda$ and require their distance to be at most
$\delta$, where $0\le\delta\le a$. Take the same initial pair $(1,1)$
and iterate
\begin{equation}\label{eq:perturbed}
 \T_\delta(A,D)=
 \big(2\lambda+\delta+(a-\delta)G(A,D),\
           \delta+(a-\delta)J(A,D)\big).
\end{equation}
We suppress $\delta$ in the trajectory notation in this section.
For $\delta=0$ we recover \eqref{eq:rec}.

\begin{proposition}[Comparison with row perturbations]\label{prop:robust}
The conclusions of Theorem~\ref{th:depth} hold with the trajectory
\eqref{eq:perturbed} for the two tables just described, with the
maximum in \eqref{eq:stationarydiam} now taken over pairs of admissible
tables and starting laws.
\end{proposition}

\subsection{The product test}
Fix $A,D$ with $0<D\le A\le1$, and let $\mu^\pm$ be the
$k$-fold products of $P^\pm(A,D)$. On a sign tuple $\omega$ write
$S(\omega)$ for its sum and set
\[
 W=(\mu^++\mu^-)/2,\qquad Z=(\mu^+-\mu^-)/2,\qquad
 T=\ind_{\{S>0\}} .
\]
On the support of $W$, for $b=D/A<1$ we have
\[
 \frac{\mu^+}{\mu^-}=\left(\frac{1+b}{1-b}\right)^S,\qquad
 \frac Z W=\tanh(S\operatorname{arctanh} b).
\]
In particular, $S>0$ implies $Z\ge bW$, and $S\le0$ implies
$Z\le0$. When $b=1$ the same implications follow directly, since
a tuple of positive mass with both signs present is impossible.
This gap between zero and the smallest positive contrast is decisive.

Write $(A',D')=\T_\delta(A,D)$ and $b'=D'/A'$. For a test
$t:\{+,-,0\}^k\to[0,1]$ and $u_+,u_-\in[0,1]$ put
\[
 q_\pm=\lambda+(a-\delta)\E_{\mu^\pm}t+\delta u_\pm .
\]
For $t=T$, $u_+=1$, $u_-=0$, reflection gives
$q_++q_-=A'$ and $q_+-q_-=D'$. In particular $0<D'\le A'\le1$.
Indeed $J>0$ since the all-plus tuple has strictly more mass under
$\mu^+$ than under $\mu^-$, and all positive tuples contribute
nonnegatively. If $\delta=a$ the strict difference is $a$.

\begin{lemma}\label{lem:test}
If $b'\le b$, all the preceding tests satisfy
\begin{equation}\label{eq:twobounds}
 |q_+-q_-|\le D',\qquad |q_+-q_-|\le b'(q_++q_-).
\end{equation}
\end{lemma}
\begin{proof}
For the difference, maximize $\sum tZ$ pointwise. For the second
inequality, maximize
\[
 q_+-q_- - b'(q_++q_-)
 =-2b'\lambda+2(a-\delta)\sum_\omega t(\omega)(Z-b'W)(\omega)
 +\delta\big((1-b')u_+-(1+b')u_-\big).
\]
Both objectives admit the same maximizer $(T,1,0)$ by the sign
conditions above. The latter objective is then zero. Reflecting every
sign and interchanging $u_+,u_-$ proves the other directions.
\end{proof}

\subsection{Why the contrasts decrease on this trajectory}
Write $b_h=D_h/A_h$. The first step has $D_1\le D_0=1$ and
$b_1\le b_0=1$, so Lemma~\ref{lem:test} holds for tests at level zero.
Suppose both inequalities hold from $h-1$ to $h$, $h\ge1$.
Lemma~\ref{lem:kernel} makes the level-$h$ pair an image of the
level-$(h-1)$ pair. Apply its matrix independently in each coordinate
and then test $T$ on the resulting tuple. This gives a test in
$[0,1]$ at level $h-1$. Leave the private choices $1,0$ unchanged.

The probabilities for this test have difference $D_{h+1}$ and sum
$A_{h+1}$. Lemma~\ref{lem:test} at level $h-1$ therefore gives
\[
 D_{h+1}\le D_h,\qquad D_{h+1}\le b_h A_{h+1}.
\]
Only now do we use Lemma~\ref{lem:test} at level $h$. This order
of argument avoids a circular assumption on $b_{h+1}$.

\subsection{Passing through an arbitrary gate}
\begin{proof}[Proof of Proposition~\ref{prop:robust} and Theorem~\ref{th:depth}]
The level-zero reference consists of two different point masses, so
it can produce any pair. Suppose the child pairs at level $h$ are
obtained by matrices $K_1,\ldots,K_k$ from the reference pair.
Conditional independence gives the product matrix
$K_1\otimes\cdots\otimes K_k$ for their joint laws.

Remove $\lambda\one$ from two corresponding rows. The remaining
subprobabilities have mass $a$, and their componentwise minimum
has mass at least $a-\delta$. Choose a common part of mass
$a-\delta$ from this minimum. The two remainders each have
mass $\delta$. Normalize the three parts separately, with arbitrary
choices for zero masses.

For an output event $E$, compose the common part's event probability
with the product matrix. Its conditional expectation given the
canonical tuple is a test $t$ as in Lemma~\ref{lem:test}. The
private parts contribute numbers $u_\pm$ in $[0,1]$ after averaging.
The two event probabilities are
\[
 |E|\lambda+(a-\delta)\E_{\mu^\pm}t+\delta u_\pm .
\]
The common floor cancels in the difference. Maximizing over $E$
bounds total variation by $D_{h+1}$. For singleton events the
floor is exactly $\lambda$, giving the second inequality in
\eqref{eq:tests}. Lemma~\ref{lem:kernel} finishes the induction.

For attainment use the common sign rule with mass $a-\delta$, the
floor in every coordinate, and mass $\delta$ on $+$ in the first
table and on $-$ in the second. Start from the corresponding pure
signs. Neutral coordinates have the same probabilities on both
sides, and grouping them gives \eqref{eq:perturbed}. The actual
distance is $D_h$. The same two tables work at all vertices.
For $\delta=0$ the two tables coincide, proving
\eqref{eq:stationarydiam}.
\end{proof}

\begin{remark}[Depth and alphabet]\label{rem:cut}
The upper comparison also works for $m=2$, using the third outcome
only as an auxiliary symbol. Attainment need not follow. A gate
with fewer than $k$ inputs ignores padded pins. Cutting a deeper
tree at depth $h$ allows arbitrary laws at the cut. In the unchanged
table case, a shallow leaf with identical laws under the two hypotheses
is obtained by a constant matrix at any remaining depth. A shallow
leaf that changes between the hypotheses cannot be treated in this way.
\end{remark}

\section{The transition of the sign recursion}\label{sec:transition}

Throughout this section $m\ge3$ and $0<a<1$. The argument has two
parts. First we locate the loss of stability of the balanced law.
Then we exclude a separate branch of biased fixed laws on the stable
side. This last step is needed even at equality.

\subsection{Two monotonicity properties}
Reflection shows that $G$ is even in $D$ and $J$ is odd. Write
$R(A,D)=J(A,D)/D$, extended as an even polynomial at zero. At
$0<A<1$ the logarithmic derivative of the product probability with
respect to $D$ at zero is $S/A$. Multiplying by $\sgn S$ and
averaging gives $R(A,0)=L(A)$, also at the endpoints by continuity.

\begin{lemma}\label{lem:derivatives}
Let $p_j$ be the probability that the other $k-1$ votes sum to $j$,
and put $w=(p_1+p_{-1})/2$, $z=(p_1-p_{-1})/2$. For $0<A<1$,
$|D|<A$,
\begin{equation}\label{eq:partial}
 J_D=k(p_0+w),\qquad G_A=k(p_0-w),\qquad
 G_D=-J_A=kz,\qquad z=Dw/A.
\end{equation}
In particular $R_A=-kw/A<0$, and $G_D>0$ when $D>0$.
At balance,
\begin{equation}\label{eq:derivbalanced}
 L'(A)=-kp_1/A,\qquad g'(A)=k(p_0-p_1),\qquad B'(A)=kp_1>0 .
\end{equation}
For $0<D<A$ we also have $R_D\le0$, so $J_D\le R\le L(A)$.
\end{lemma}

\begin{proof}
Differentiate one factor of the product law and multiply by $k$.
The signed changes in the probabilities of $+,-,0$ are
$(1/2,-1/2,0)$ for $D$ and $(1/2,1/2,-1)$ for $A$.
Only the three remaining sums $0,1,-1$ contribute, giving the first
three identities. Reflection of every tuple of sum one multiplies its
probability by $(A-D)/(A+D)$. This gives the last identity.
Now differentiate $J=DR$ and $B=AL-g$ to obtain the assertions about
$A$. Positivity of $p_1$ follows by taking one plus and the rest neutral.

Condition on $N$, the binomial number of active votes with parameters
$k,A$. Let $f_n(t)$ be the mean sign of the sum of $n$ independent
$\pm1$ votes of mean $t=D/A$. Then $f_0=0$ and $f_{2j}=f_{2j-1}$
for $j\ge1$. Indeed, deletion of a uniformly chosen vote preserves
the majority on a nontie and gives mean zero on a tie. Differentiating
the odd binomial tail and cancelling neighboring terms gives
\[
 f'_{2j+1}(t)=(2j+1)\binom{2j}{j}4^{-j}(1-t^2)^j.
\]
Thus $f_n(t)/t$ is nonincreasing on $0<t\le1$. Averaging over $N$
and dividing by $A$ proves the last assertion.
\end{proof}

\subsection{The balanced fixed law}
Put $r=2/m$. The equation
\begin{equation}\label{eq:H}
 H=(1-a)r+ag(H)
\end{equation}
has a unique root in $(0,1)$, with $ag'(H)<1$.
To see this, extract the probability of a zero sum by integration,
\[
 g(x)=1-\frac1{2\pi}\int_{-\pi}^{\pi}
          (1-x+x\cos\theta)^k\,\dd\theta .
\]
For even $k$, $g''\le0$. For odd $k$, $g'''\ge0$ and $g''(0)<0$.
The function $(1-a)r+ag(x)-x$ starts positive and ends negative.
Its derivative decreases, possibly followed in the odd case by an
increase. Any final increasing segment of the function itself lies
strictly below zero. This proves the claimed single downward crossing,
including strict negativity of the derivative there.

Since $t^k\le t^2$ on $[-1,1]$,
$g(x)\ge2x-3x^2/2$, strictly for $k>2$ and $x>0$. Hence $g(r)\ge r$
and $H\ge r$. By \eqref{eq:H}, $g(H)\ge H\ge r$. Increasing $a$
therefore makes $H$ weakly larger, by the crossing just proved.
The root is continuous in $a$ and tends to $r$ at zero. Since
\[
 H(aL(H)-1)=aB(H)-(1-a)r ,
\]
the sign changes exactly once as $a$ increases from zero to one.
Indeed the right side is strictly increasing, starts at $-r$ and has
positive limit since $B(r)>0$. Eliminating $a$ at equality gives
\eqref{eq:criticalroot}--\eqref{eq:threshold}. Strict increase of $B$
and strict decrease of $L$ also give uniqueness of the scalar root
without reference to $H$.

\subsection{The greatest fixed law}
Order the symbols by $-<0<+$. The law with coordinates $(A_2,D_2)$
stochastically dominates the law with coordinates $(A_1,D_1)$ precisely
when its two upper tail probabilities are at least as large, or
\begin{equation}\label{eq:stoch}
 D_2-D_1\ge |A_2-A_1|.
\end{equation}
The map $\T$ is increasing in this order. Couple the votes by common
quantiles, apply the increasing sign rule and use identical uniform
resets. From pure plus, the iterates decrease to a limit because both
tail probabilities decrease. By continuity the limit is a fixed law,
and by induction it dominates every fixed law, in particular $(H,0)$.

\begin{proposition}\label{prop:biased}
There is a fixed law with $D>0$ exactly when $a>a_*$. In this case
there is exactly one such law, and it is the limit from pure plus.
\end{proposition}
\begin{proof}
Every fixed law is interior because of the positive floor on both
signs and at least one neutral symbol. A positive fixed bias implies
$G(A,D)>g(A)$ by Lemma~\ref{lem:derivatives}, hence $A>H$ by the
crossing in \eqref{eq:H}. Consequently
\[
 1=aR(A,D)\le aL(A)<aL(H).
\]
Conversely, when $aL(H)>1$, apply $\T$ to $(H,t)$ for small $t>0$.
The change in active mass is $O(t^2)$ and the increase in bias is
$(aL(H)-1)t+O(t^3)$. By \eqref{eq:stoch} this law moves upward.
Its iterates converge to a fixed law of bias at least $t$.

For uniqueness suppose $0<D_1<D_2$ at two fixed laws. We have
$A_1\ge A_2>D_2$. Otherwise, increasing $A$ strictly lowers $R$
and increasing $D$ cannot increase it. For each intermediate $D$,
the equation $R(A,D)=1/a$ is bracketed by $A_2,A_1$. It defines a
differentiable graph with $A'\le0$ by $R_A<0$. Along this graph
$aG_A<aJ_D\le aR=1$, and hence
\[
 \frac{\dd}{\dd D}\,[2\lambda+aG(A(D),D)-A(D)]
   =aG_D+(aG_A-1)A'>0 .
\]
This excludes two zeros. Equal biases already force equal masses by
strict decrease in $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:poly}, apart from the rate]
For $a\le a_*$ the greatest fixed law is $(H,0)$ and $D_h\to0$.
The compact images $Q_P^h(\Delta_m)$ are nested and have diameters at
most $D_h$ by Theorem~\ref{th:depth}. Their intersection is a singleton,
which $Q_P$ maps into itself. It contains every fixed law and the
diameter bound gives uniform convergence.

For $a>a_*$ reflect the positive fixed law. Both laws lift to fixed
laws of the same symmetric sign table on $[m]$. Assign mass $\lambda$
to every nondesignated neutral symbol and the remaining neutral mass
to the designated one. This is precisely the split produced by the
gate. Interchanging its two signed outputs exchanges the fixed laws,
giving a cycle of least period two. At $a=1$ the pure signs themselves
work. At $a=0$ every row is uniform.
\end{proof}

\subsection{An independent test for the threshold}\label{sec:walk}
There is a second way to locate the transition. It uses only finite
walks and the comparison order, and gives a short check on the equality
case. Let $Z_j(A,D)$ be the probability of a tie after $j$ votes,
with $Z_0=1$. Then
\begin{equation}\label{eq:walk}
 R(A,D)=\sum_{j=0}^{k-1}Z_j(A,D).
\end{equation}
Indeed, on adding a vote the change in mean sign from a tie is
$D Z_j$. The changes from sums $1$ and $-1$ cancel by reflection,
since their probabilities multiplied by $(A-D)/2$ and $(A+D)/2$,
respectively, are equal. Summing and continuing to $D=0$ proves
\eqref{eq:walk}. In particular $L(A)$ is the expected number of
visits to zero before the $k$th step at balance, counting the start.
Every tied tuple with $i$ votes of each sign contributes
$((A^2-D^2)/4)^i(1-A)^{j-2i}$. This gives $R(A,D)\le L(A)$ and,
for $0<D\le A<1$ and $k\ge2$, $G(A,D)>g(A)$.

Write $x=x_*$. If $aL(x)\le1$, then $aB(x)\le2\lambda$ by
\eqref{eq:criticalroot}. At a biased fixed point $1=aR(A,D)$
forces $A\le x$ by strict decrease of $L$. But then
\[
 2\lambda=A-aG(A,D)<aB(A)\le aB(x)\le2\lambda .
\]
Conversely, if $aL(x)>1$ then $aB(x)>2\lambda$. For small positive
$t$, the update of $(x,t)$ strictly increases both $t$ and its
contrast $t/x$, since $aR(x,t)>1$ and
$axR(x,t)>2\lambda+aG(x,t)$. This pair is a stochastic image of the
depth-zero pair. If it is an image of the depth-$h$ pair, applying
its sign test after the $k$ independent image matrices and using
Lemma~\ref{lem:test} shows that its update is an image of the
depth-$(h+1)$ pair. By Lemma~\ref{lem:kernel} its update also
dominates the starting pair. Induction therefore gives $D_h\ge t$
for every $h$. This argument bypasses any assumption about the
stability of the balanced law.

\subsection{The critical rate}\label{sec:rate}
In the next formulas use $Y=D^2$ as the second variable of the even
polynomials $G,R$. At $(A,Y)=(H,0)$ and $a=a_*$ put
\begin{equation}\label{eq:kappa}
 c=ag'(H),\quad u=aG_Y,\quad v=aR_A,\quad w_0=aR_Y,\qquad
 \kappa=-w_0-\frac{vu}{1-c}.
\end{equation}
By \eqref{eq:partial} and positivity of $p_0,p_1$ at balance,
\[
 |c|<ak(p_0+p_1)=1,\qquad
 u=\frac{akp_1}{2H}>0,\quad v=-2u,\quad w_0\le0 .
\]
In particular $\kappa>0$ even if $R$ does not depend on $D$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:poly}]
For $0<a<a_*$ we have $D_{h+1}/D_h\to aL(H)<1$ by continuity.
At criticality write $X=A-H$ and use a prime to denote one further
iterate. Both $X,Y$ tend to zero and $Y'/Y=(aR)^2\to1$.
Expansion of the mass component yields
\[
 X'=(c+o(1))X+(u+o(1))Y,\qquad
 \frac{X'}{Y'}=(c+o(1))\frac X Y+u+o(1).
\]
Subtract $u/(1-c)$ in the second relation. The resulting recurrence
has multiplier eventually bounded in modulus by a number less than one
and an additive term tending to zero. Iteration gives $X/Y\to u/(1-c)$.
Inserting this into the bias equation gives
\[
 \frac{D'}D=1+vX+w_0Y+o(|X|+Y)=1-\kappa Y+o(Y).
\]
Thus $1/Y'-1/Y\to2\kappa$. Summing the increments proves
$D_h\sim(2\kappa h)^{-1/2}$.
\end{proof}

\subsection{Two parameter limits}
For fixed $k$ and $m\to\infty$, \eqref{eq:criticalroot} forces
$x_*\to0$. At balance $B(x)=\E(|S|-1)_+$, where $t_+=\max(t,0)$.
Exactly two active votes with the same sign supply the leading term.
Thus
\[
 B(x)=k(k-1)x^2/4+O(x^3),\qquad
 x_*\sim\sqrt{8/(km)},\qquad a_*\to1/k,\qquad \crit\to1-1/k.
\]
For fixed $m$ and $k\to\infty$, $x_*\ge 2/m$. At balance the bounded
summands satisfy the triangular array central limit theorem, so
$S/\sqrt{kx_*}$ tends in distribution to a standard normal. Its
second moment is one, giving uniform integrability of its absolute
value. Hence $L(x_*)\sim\sqrt{2k/(\pi x_*)}$ and $a_*\to0$.
Equation~\eqref{eq:H} gives $x_*\to2/m$ and
$a_*\sim\sqrt{\pi/(mk)}$.

\section{Fixed-point sensitivity}\label{sec:sensitivity}

For positive $\lambda<1/m$, let $d(\delta)$ be the supremum of
$\TV(x,y)$ over fixed laws of two degree-$k$ tables with floor
$\lambda$ and corresponding rows at distance at most $\delta$.
The distance is measured after including the floor. Allowing
different fixed laws of one map also defines $d(0)$ when stability
fails.

\begin{theorem}\label{th:response}
For $m\ge3$ and $0\le\delta\le a$, $d(\delta)$ is the limiting bias
of the recursion \eqref{eq:perturbed} from pure plus. The supremum
is attained. As $\delta\downarrow0$,
\begin{equation}\label{eq:response}
 d(\delta)\sim
 \begin{cases}
  \delta/(1-aL(H)), & a<a_*,\\
  (\delta/\kappa)^{1/3}, & a=a_* .
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
Unroll the two fixed-point equations to any depth. The bound follows
from Proposition~\ref{prop:robust}. Its attaining table on the positive
side still preserves stochastic order, as the private output is
constant. Hence iteration from pure plus converges to a fixed law.
Reflection gives the second law and the two neutral splits agree.
This proves attainment, including $\delta=a$.

For $a\le a_*$ the extremal fixed law tends to $(H,0)$ as
$\delta\downarrow0$ by compactness, continuity and uniqueness at zero.
Its bias $D=d(\delta)$ satisfies
\[
 \delta=D[1-(a-\delta)R(A,D)] .
\]
This gives the first equivalent. At equality the bracket tends to
zero. By the implicit function theorem applied to the mass equation,
since $1-c>0$, we have
\[
 A-H=\frac{u}{1-c}D^2+o(D^2)+O(\delta).
\]
Substitution yields $\delta=\kappa D^3+o(D^3)+O(\delta D)$, giving
the second equivalent. In particular no larger uniform H\"older
exponent is possible at criticality.
\end{proof}

\begin{corollary}[Uniform teleportation]\label{cor:pagerank}
Consider the multilinear PageRank iteration
$x\mapsto(1-a)\one/m+a Q_R(x)$ for an arbitrary stochastic tensor
$R$ of order $k+1$ on $m\ge3$ symbols. The universal range of
uniqueness and convergence is $0\le a\le a_*$. For $a>0$, the exact
modulus for changes of at most $\rho$ in TV per row of $R$ is
$d(a\rho)$ when $a<1$.
\end{corollary}
\begin{proof}
Use \eqref{eq:reset} in both directions. Corresponding row differences
are multiplied by $a$. The extremal tensors are symmetric in their
$k$ input indices, so imposing this symmetry gives the same answer.
\end{proof}
This refines the sufficient contraction range $a<1/k$ for this
teleportation law \cite{GLY}. In fact $L(x_*)<L(0)=k$.
The uniformity assumption matters in the comparison of singleton events.

\section{The quadratic problem}\label{sec:quadratic}
\subsection{Three or more symbols}
When $k=2$,
\[
 G(A,D)=2A-\tfrac32 A^2+\tfrac12D^2,\qquad
 J(A,D)=(2-A)D .
\]
Consequently $L(x)=2-x$ and $B(x)=x^2/2$.
Solving \eqref{eq:criticalroot} gives
\[
 x_*=\frac{2}{1+\sqrt{m+1}},\qquad
 a_*=\frac{1+1/\sqrt{m+1}}{2}.
\]
\begin{proof}[Proof of Theorem~\ref{th:main} for $m\ge3$]
Insert this value in Theorem~\ref{th:poly}. At a biased fixed law,
the second equation forces $A=s=2-1/a$. The first then gives
$D^2=s^2-4\lambda/a$. Thus the exact limiting diameter is
\[
 \lim_{h\to\infty}D_h=
 \begin{cases}
 0,&a\le a_*,\\
 \sqrt{(2-1/a)^2-4\lambda/a},&a>a_* .
 \end{cases}
\]
The two tables in the proof of Theorem~\ref{th:poly} have smallest
entry exactly $\lambda$. Taking any floor strictly between a proposed
smaller bound and $\gamma_m$ disproves even the strict-entry version.
\end{proof}
At equality $H=2-1/a$, $c=3-4a$, $u=a/2$, $v=-a$ and $w_0=0$.
Thus $\sqrt{h}\,D_h\to\sqrt{4a-2}/a$. The same recursion supplies both
the sharp bound and the saturation of its rate.

\subsection{The two-symbol operator}\label{sec:two}

Here we consider a fixed table. The one-dimensional discriminant
classification away from the boundary is classical. See Karim and
Hamzah \cite[p.~1123, Theorems~2--3]{KH}, who credit Lyubich. We give
the argument including the endpoint and the optimization over entries.

Let $x$ be the mass on the first symbol. Every two-symbol table with
entries at least $\lambda>0$ induces
\begin{equation}\label{eq:binary}
 f(x)=A(1-x)^2+2Bx(1-x)+Cx^2=ux^2+vx+A ,
\end{equation}
where $A,B,C\in[\lambda,1-\lambda]$, $u=A-2B+C$, $v=2(B-A)$.
Here $B$ averages the first-output probabilities of the two mixed
rows. Conversely each such triple is realized by making those rows
equal. Since $f(0)>0$ and $f(1)<1$, the polynomial $f(x)-x$ has
exactly one zero $t$ in $[0,1]$ and crosses downwards there.

\begin{proposition}\label{prop:binary}
For \eqref{eq:binary} put $E=(1-2B)^2+4A(1-C)$. If $E\le4$ then
$f^h$ converges uniformly to $t$. If $E>4$ then $f$ has a two-cycle.
\end{proposition}
\begin{proof}
If $u=0$, then $|v|=|C-A|\le1-2\lambda<1$ and $E=(v-1)^2<4$.
Otherwise the discriminant of $f(x)-x$ is
$(v-1)^2-4uA=E$. The downward crossing gives $f'(t)=1-\sqrt E$.
Using $f^2$ for the second iterate, we have
\begin{equation}\label{eq:factor}
 f^2(x)-x=(f(x)-x)\big[1+v+u(x+f(x))\big].
\end{equation}
The bracket is a quadratic of leading coefficient $u^2$ and
discriminant $u^2(E-4)$. If $E<4$ it has no real zero. If $E=4$,
the only zero is $t$, since its value there is $1+f'(t)=0$.
In both cases $t$ is the only fixed point of $f^2$, and
$f^2(x)>x$ for $0\le x<t$.

To see uniform convergence, let $[l,r]$ be the intersection of the
nested compact intervals $f^h([0,1])$. It contains $t$, and $f$ maps
it onto itself. Indeed, each point of the intersection has a preimage
in each interval. A subsequential limit of these preimages belongs
to the intersection and is still a preimage.

If $r>t$, a preimage of $r$ in $[l,r]$ must be below $t$, since
$f(y)<y$ for $y>t$. Likewise if $l<t$, a preimage of $l$ must be above
$t$. Hence if $l<r$ there are $c<t<b$ in the interval with
$f(c)=r$ and $f(b)=l$. As $t<b\le r$, some $x\in[c,t)$ satisfies
$f(x)=b$. Then $f^2(x)=l\le x$, a contradiction. So the intervals
shrink to $\{t\}$, which proves uniform convergence.

Finally, if $E>4$, then $(f^2)'(t)=(1-\sqrt E)^2>1$.
Thus $f^2(x)-x$ is negative just to the left of $t$ and positive
at zero. A zero strictly between zero and $t$ forms a two-cycle
with its image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} for $m=2$]
The maximum of $E$ over the coefficient cube is
\[
 (1-2\lambda)^2+4(1-\lambda)^2=5-12\lambda+8\lambda^2 .
\]
It is attained at $A=1-\lambda$, $B=C=\lambda$. On $(0,1/2]$
the maximum is at most four precisely when
$\lambda\ge(3-\sqrt7)/4$. Proposition~\ref{prop:binary} proves the
upper bound, including equality. The maximizing triple gives
$f(x)=\lambda+(1-2\lambda)(1-x)^2$ and a two-cycle for each
$0<\lambda<\gamma_2$, proving sharpness.
\end{proof}

\begin{remark}[Binary normalization]
Theorem~7 of \cite{GR} and Theorem~2.28 of \cite{GMR} print
$(3-\sqrt7)/2$ for the binary constant. Under the per-entry
normalization printed there, the calculation above gives
$(3-\sqrt7)/4$. Twice the entry floor is the total uniform reset
probability in dimension two. We make no attribution concerning
the origin of the difference. The value in \eqref{eq:gamma} also
appears in the distinct problem of noisy Boolean formulas \cite{U}.
\end{remark}

\section{Restoration from arbitrary positive bias}\label{sec:restore}
For the computation problem it is insufficient to know that the
iterates from two pure signs stay separated. A logical operation
can change the neutral mass, and its output law need not be comparable
in stochastic order to the balanced law.

\begin{lemma}[Restoration]\label{lem:restore}
Let $a_*<a<1$, $m\ge3$. Iteration of $\T$ from every law with
$D>0$ converges to the positive fixed law. Convergence is uniform on
$D\ge d$ for each $d>0$. Reflection gives the corresponding negative
statement.
\end{lemma}
\begin{proof}
It suffices to reach $|A-H|<D$. By \eqref{eq:stoch} such a law
dominates $(H,t)$ for sufficiently small $t>0$. Its iterates lie
between the increasing iterates from $(H,t)$ and the decreasing
iterates from pure plus, which have the same limit by
Proposition~\ref{prop:biased}. Positive bias remains positive by
the conditional majority calculation in Lemma~\ref{lem:derivatives}.
After one step the three probabilities are bounded away from zero.

Put $x=(A-H)/D$ and integrate \eqref{eq:partial} along the segment
$(A_s,D_s)=(H+s(A-H),sD)$, $0\le s\le1$. Denote the averages of
$p_0,w,z$ by $p,b,e$, respectively. Then $p,b>0$ and
$0\le e\le bD/A$, since $D_s/A_s\le D/A$. Writing $x'$ for the new
ratio gives
\begin{equation}\label{eq:x}
 x'=\frac{(p-b)x+e}{p+b-ex},\qquad p+b-ex=J(A,D)/(kD)>0 .
\end{equation}
For $x\le-1$, the inequalities $|p-b|<p+b$ and $e\le e x^2$
give $|x'|<|x|$. For $x\ge1$ we have $e/b\le D/A<1/x$,
whence $e(1+x^2)<2bx$ and $x'<x$.

It remains to prevent overshoot, that is, to show $x'>-x$ when
$x\ge1$. This is equivalent to
\begin{equation}\label{eq:overshoot}
 g(H)-G(A,D)<(A-H)R(A,D).
\end{equation}
For odd $k$ the integral for $g$ shows $g'\ge0$ and we have
$G(A,D)\ge g(A)$. For even $k$, put
\[
 b_0=\sqrt{A^2-D^2},\qquad \rho=1-A+b_0,\qquad y=b_0/\rho .
\]
Then $H\le A-D<b_0\le y\le A$ and $0<\rho\le1$.
Relative to the balanced law of mass $y$, a vote $j$ has likelihood
factor $\rho e^{j\theta}$, where $\sinh\theta=D/b_0$. Consequently
\[
 1-G(A,D)=\rho^k(1-g(y)),\qquad R(A,D)\ge\rho^{k-1}L(y).
\]
For the inequality, pair opposite sums $j,-j$ and use
$\sinh(j\theta)\ge j\sinh\theta$ for positive integers $j$, together
with $b_0=\rho y$. By concavity of $g$ and $-g'(y)<L(y)$,
\begin{align*}
 g(H)-G(A,D)&\le \rho^k[g(H)-g(y)]\\
 &\le-\rho^k g'(y)(y-H)<\rho^k L(y)(y-H)
 \le (A-H)R(A,D).
\end{align*}

If entry never occurs, $|x|$ decreases to a limit at least one.
Take a convergent subsequence of $(A,D,x)$. A positive limiting bias
contradicts the strict decrease at the limit, which is interior.
At zero limiting bias we have $A\to H$ along the subsequence and
$e\to0$. Equation~\eqref{eq:x} then gives a limiting factor
$|p-b|/(p+b)<1$, again impossible.

Entry is an open condition at a finite time. Near each starting law
with $D\ge d$ the same time and a common sufficiently small $t>0$
work. A finite subcover of this compact set gives bounded entry times
and one positive lower comparison by taking the smallest of the
finitely many $t$'s. The two bounding sequences give uniform convergence.
\end{proof}

\subsection{An alternative using balanced auxiliary inputs}\label{sec:calibration}
For the computation theorem there is a second way to enter
$|A-H|<D$. It avoids the overshoot estimate \eqref{eq:overshoot},
at the cost of auxiliary subformulas. We give it because it separates
the ability to initialize a balanced law from its local amplifying
property.

First, the balanced law $(H,0)$ can be approximated arbitrarily well
by formulas using only constants. Let $K$ be the closure of the active
masses of such formulas with exactly zero bias. It is nonempty since a
gate intending neutral has zero bias. Applying the noisy sign gate to
$k$ independent balanced inputs of masses in $K$ gives another member
of $K$ by continuity and reflection. In particular $f(x)=2\lambda+ag(x)$
maps $K$ into itself. Its unique downward crossing with the diagonal
implies $\min K\le H\le\max K$. If $H$ were missing, let $l<u$
be the two ends of the complementary interval containing $H$.
Then $f(l)\ge u$ and $f(u)\le l$. Change the $k$ inputs of mass $l$
to mass $u$ one at a time. Every resulting output mass belongs to $K$,
and each change is at most $a(u-l)$ by TV contraction on the changed
pin. This cannot cross a gap of length $u-l$ since $a<1$.

Next, use one signal pin and $k-1$ independent auxiliary inputs with
the ideal balanced law. The update is affine in the signal law.
By \eqref{eq:partial} at balance it acts exactly as
\[
 A'-H=a(p_0-p_1)(A-H),\qquad D'=a(p_0+p_1)D .
\]
Thus $|A-H|/|D|$ contracts by the fixed factor
$|p_0-p_1|/(p_0+p_1)<1$, and the sign of the bias is preserved.
For $|D|\ge d>0$ finitely many such steps put the entire compact set
strictly inside the desired region with a common nonzero bias bound.
By continuity the same is true with sufficiently accurate balanced
auxiliaries from the first paragraph. Independent replication and the
order squeeze at the start of Lemma~\ref{lem:restore} finish the
construction. No external source of random bits is used.

\section{From restored bits to an arbitrary output}\label{sec:coding}

In this section all signs refer to two designated physical labels
and the neutral group. A gate intending zero uses a fixed neutral
label. A replica always means a fresh copy of the entire subformula,
with independent errors. Copies can have the same input variables.
Conditional on the assignment, the copies are independent.

\subsection{Logical operations}
Suppose $a_*<a<1$ and denote the positive fixed coordinates by
$(A,D)$. Use the laws with coordinates $(A,D)$ and $(A,-D)$ to represent true and
false, respectively. We first show that every predicate can be
computed with its grouped law arbitrarily close to the desired
representative, uniformly in the input assignment.

Adapt the NAND construction of \cite{THC}. Given signs $X,Y$ and
replicas $X',Y'$, use three noisy gates with intended outputs
\[
 U\gets\sgn(X+Y),\qquad V\gets-X'Y',\qquad W\gets\sgn(V-U).
\]
Here the letters on the left stand for the actual noisy gate outputs.
Write $A_Z,M_Z$ for active mass and mean sign. For independent signs
$Z_1,Z_2$,
\[
 \E\sgn(Z_1+Z_2)
 =\tfrac12[(2-A_{Z_2})M_{Z_1}+(2-A_{Z_1})M_{Z_2}],
\]
as one sees by subtracting the excess of the sum on equal nonzero
signs. At ideal input means $iD,jD$, with $i,j\in\{1,-1\}$, this gives
\begin{align*}
 M_U&=a(2-A)(i+j)D/2, & M_V&=-aijD^2,\\
 M_W&=\tfrac a2[(2-A_U)M_V-(2-A_V)M_U].
\end{align*}
The last expression is negative on two true inputs and positive on
mixed inputs. On two false inputs use $A_V\le2\lambda+a$ and
$A_U\ge |M_U|+2\lambda\ge aD+2\lambda$. Then
\[
 D(2-A_U)\le D(2-2\lambda-aD)<2-2\lambda-a
 \le(2-A_V)(2-A).
\]
Indeed $t(2-2\lambda-at)$ is increasing on $[0,1]$ since
$1-\lambda-a>0$, and $D<1$. This proves positivity also in this case.

By continuity there are neighborhoods of the two codes and a fixed
$d>0$ such that the raw NAND has the required signed mean of magnitude
at least $d$ for every permitted input pair. By Lemma~\ref{lem:restore}
a common finite number of sign levels brings every such output into
the desired neighborhoods. These levels use $k$ replicas at each
vertex. A test of membership of a primary input in any subset, with
intended output $+$ or $-$, starts at mean $\pm a$ and can also be
restored. The same holds for a constant predicate. NAND and these
tests express every predicate, for instance by a disjunction over
satisfying assignments. Induction gives the stated neighborhoods
at arbitrary logical depth. They can be chosen arbitrarily small
by increasing the restoration depth.

\subsection{Selection of a physical label}
A family of accurate coded predicates still requires a noisy
conversion to a single output. We give an explicit conversion in
which the last label participates in each step.

For $1\le i<m$ let $X_i$ represent $[f=i]$. Let $Y_i$ represent
false for $i<m-1$ and $[f=m]$ for $i=m-1$. Use disjoint formulas.
Form $B_i$ by a noisy gate with intended sign $\sgn(X_i-Y_i)$.
With ideal codes exactly one step is active. Its mean is
$\mu=a(2-A)D$ if the target is $i$, and $-\mu$ if the target is
$m$. At every inactive step the two signs are equiprobable.

Initialize a register at the uniform law for the moment. At step $i$
apply a noisy two-input gate to the register and $B_i$. If the old
label lies in $\{i,m\}$, the intended new label is $i$ for plus,
$m$ for minus, and unchanged for zero. Outside the pair keep the
old label. An inactive step before noise averages the two masses
with weights $1-b,b$, where $b=\Prob(B_i=+)=\Prob(B_i=-)$.
Noise multiplies all deviations from uniform by $a$.

The register remains uniform until the active step. That step creates
an excess $a\mu/m$ at the target, an equal deficit at its partner
and zero deviation elsewhere. No later pair contains the target,
since label $m$ can be selected only at the last step. All rival
deviations stay nonpositive. Thus both the excess above $1/m$ and
the lead over each rival are at least
\begin{equation}\label{eq:margin}
 a^{m-1}\mu/m>0 .
\end{equation}
A chain of noisy projections starting from a constant approaches
uniform, with deviations multiplied by $a$ per step. The entire
selection has fixed finite size for fixed $m$. Its output probabilities
are continuous in the starting law and the code laws. There are only
$m$ target patterns. Consequently sufficiently long initialization
and sufficiently accurate codes preserve at least half the bound in
\eqref{eq:margin}, independently of $n$ and $f$.

At zero error use ordinary predicate logic and noiseless selection,
for example starting at $m$ and setting the register to $i$ whenever
$[f=i]$ is true. This proves achievability in Theorem~\ref{th:formula}.

\section{The converse and the plurality benchmark}\label{sec:plurality}

\subsection{The need for all labels}
Take $f(x)=\sum_i x_i\bmod m$, identifying labels with residues.
For $h=\lfloor\log_k n\rfloor$ there are at most
$(k^h-1)/(k-1)<n$ vertices strictly closer to the output than depth
$h$. Some variable has no occurrence there. Freeze all other variables
and vary this one. Index the resulting laws $P_j$ by the required
output $j$. For any reference $l$, \eqref{eq:success} implies
\begin{equation}\label{eq:deep}
 1+m\eta\le\sum_j P_j(j)
 \le\sum_jP_l(j)+(m-1)\max_{i,j}\TV(P_i,P_j).
\end{equation}
Using all the labels is important. A bound above $1/m$ for two
distinct required labels alone need not imply distinguishability.

By cutting at depth $h$ as in Remark~\ref{rem:cut}, the last maximum
is at most $D_h$. If $0<a\le a_*$ this tends to zero, contradicting
\eqref{eq:deep}. At $a=0$ the output of any noisy gate is uniform
and a single primary leaf cannot compute this function for $n>1$.
This completes the proof of Theorem~\ref{th:formula}.

\subsection{A strict comparison}
Let $M$ be the largest occupancy among $m$ labels in $k$ uniform
independent draws. For plurality, breaking ties by first input
position, set
\begin{equation}\label{eq:plural}
 C=\frac{m\E M-k}{m-1},\qquad
 \eps_{\rm TC}=\frac{m-1}{m}\left(1-\frac1C\right).
\end{equation}
This is the local benchmark of \cite[Lemma~8]{THC} for odd $k$.
Indeed the derivative of the plurality map at uniform commutes
with label permutations and hence acts by a scalar on the zero-sum
subspace. If $T$ indicates a win by label one and $N_i$ counts
label $i$, then $\E TN_1=\E M/m$ and
$\E TN_2=(k-\E M)/(m(m-1))$ by symmetry. Differentiating in direction
$e_1-e_2$ gives $m\E[T(N_1-N_2)]=C$. The noisy derivative is $aC$.
The occupancy excess $M-k/m$ has positive expectation, so $C>0$.

\begin{proposition}\label{prop:plural}
For every $m\ge3$, $k\ge2$ we have $\crit>\eps_{\rm TC}$.
\end{proposition}
\begin{proof}
For $k=2$, $C=1$. Suppose $k>2$. At the critical point write $x=x_*$
and $a=a_*$. Then $x>2/m$ by \eqref{eq:H} and the strict comparison
with the quadratic $g$. Take sign probabilities $x(1\pm t)/2$.
Retain each active sign with probability $2/(mx)$ as label one or
two, respectively. Send the remaining outcomes uniformly to labels
$3,\ldots,m$. This gives probabilities $(1\pm t)/m$ on the first two
labels, $1/m$ elsewhere. This randomization is only for comparing
derivatives.

Pull the label-one plurality test back through these independent
channels to a test $T$ on sign tuples. At $t=0$ its noisy probability
is $\lambda+a\E T=1/m$ and the derivative is $a\E ST=aC/m$, since
the score is $S$. Thus
\[
 (aC-1)/m=a\E[(S-1)T]-\lambda
 <a\E(S-1)_+-\lambda=aB(x)/2-\lambda=0 .
\]
Strictness holds already on the all-plus tuple, which can lose all
its signs and then cannot elect label one. The final equality
follows from \eqref{eq:criticalroot}. This proves the claim.
\end{proof}
In particular the benchmark itself lies in the reliable range.
The conjecture in \cite[Sec.~V]{THC} concerns existence up to this
benchmark. Its authors explicitly allow the possibility of larger
thresholds. Our encoding first distinguishes two logical values
and only at the end produces a physical label. It does not show
that iterating plurality has a larger threshold.

\section{Above the uniform-output point}\label{sec:high}
Let $(m-1)/m<\eps\le1$, and in this section put
$r=1-\eps$, $\ell=\eps/(m-1)$ and $b=\ell-r$. The channel is
$p\mapsto\ell\one-bp$. Its smallest entry is now $r$.
Allow a circuit to be a finite acyclic graph with the same local gate
noise and at most $k$ inputs per gate, with no restriction on reuse.
Depth of a changed input means the minimum number of gates on a
path from it to the output, with missing paths assigned infinite length.

\begin{theorem}\label{th:wrong}
For $m\ge3$, $k\ge2$ and $\eps=1$, the maximal TV for input changes
at depth at least $h$ is the same for circuits and formulas and equals
\[
 d_0=1,\qquad d_{h+1}=\frac{1-(1-d_h)^k}{m-1}.
\]
In either model reliable computation is possible at $\eps=1$ exactly
when $k\ge m$. In this case it is possible throughout some interval
ending at one. If $k<m$ it is impossible everywhere above the
uniform-output point.
\end{theorem}

\begin{proof}
At any noise in this section, two different intended labels yield
laws at TV distance $b$. Couple the two circuit evaluations in
topological order. At each gate, use a fresh independent Bernoulli
indicator of mean $b$. When intended values differ, sample the common
part of their laws on a zero indicator and the disjoint remainders
on a one. When they agree, use the same sample on both sides.
A discrepancy requires a path of ones from a changed input.

Write $s_0=1$, $s_{h+1}=b[1-(1-s_h)^k]$. The probability of such
a path is at most $s_h$. Indeed, the events of no path through each
parent are decreasing in independent indicators. Their intersection
has probability at least the product of their probabilities, even
with repeated parents. To see the association inequality for two
decreasing functions, condition on the last indicator, use induction
on the others and observe that the two conditional means have
nonnegative covariance on a single bit. Iterate for several events.
The root indicator is independent of its ancestors, proving the bound
by induction on $h$.

If $kb\le1$, $s_h\to0$, since the recursion strictly reduces every
positive value. The counting argument in \eqref{eq:deep} applies to
paths after unfolding the graph for counting only. This proves
impossibility, in particular throughout this range of noise if $k<m$.

At error one, fix a marker symbol. To report a positive test intend
a different symbol, and otherwise intend the marker. Only a positive
test can produce the marker, with probability $b=1/(m-1)$.
A tree testing for at least one marker among $k$ independent children
updates their common marker probability by
$F(p)=b[1-(1-p)^k]$. Starting with a present versus absent marker
gives probabilities $d_h$ versus zero at the root, proving exactness.

If $kb>1$, strict concavity gives a unique positive fixed point $p_*$
of $F$, attracting every positive starting probability by monotonicity.
Fix $0<d<p_*$. Encode true by marker probability at least $d$ and
false by zero. A literal, including a complemented literal, has this
encoding. Marker AND and OR of two independent copies produce at
least $bd^2$ on true and zero on false. A uniform finite number of
iterations of $F$ restores a strict true margin. AND and OR of
literals express every predicate.

Use independent marker predicates for $[f=i]$, $1\le i\le m$.
Starting from uniform, at step $i$ move label $i+1$ (cyclically) to
$i$ if the marker is present, leaving all else unchanged. Follow the
noisy update by a noisy identity. Together the channels scale deviations
of the intended law from uniform by $b^2$. Only the true step moves
mass. Its final excess at the target is at least $b^{2m}d/m$, and all
rivals are at or below baseline. Repeated noisy identities on a
constant approximate uniform to any fixed accuracy, since $b<1$.

For persistence, permit false marker probability at most $e>0$.
After each raw logical gate apply a marker AND to two independent
replicas of its output. At error one the true probability is at least
$b^3d^4$, and a false probability at most $2be$ before this extra AND
is at most $4b^3e^2$ after it. Choose a fixed number of restoration
levels giving a strict true margin. Since $F(p)\le kbp$, the restored
false bound is still $O(e^2)$. Choose the initialization accuracy
and then $e$ small enough for strict register margins and a restored
false bound strictly below $e$. Literals satisfy both code constraints
strictly at error one. These finite operations are continuous on
the compact sets of permitted input probabilities. All strict margins
persist for $\eps$ sufficiently close to one, independently of logical
depth.
\end{proof}

\subsection{What remains between the two ranges}
One can use an information bound to improve the upper exclusion
interval. We spell out the implication for this model to identify
the gap left by Theorem~\ref{th:wrong}. For the symmetric channel with
signed gain $\alpha=1-m\eps/(m-1)$ the unrestricted KL contraction
coefficient is \cite[Proposition~38]{GP}
\[
 \theta=\frac{m\alpha^2}{2+(m-2)\alpha}.
\]
The information percolation argument of \cite{PW} excludes reliable
computation for $k\theta\le1$, even with unrestricted reuse.
Indeed let a fair bit $B$ select two settings of one input. At a
latest requested gate with output $Z$, inputs $V$ and other retained
earlier wires $W$, conditional data processing gives
\[
 I(B;W,Z)\le (1-\theta)I(B;W)+\theta I(B;W,V).
\]
The fresh noise is independent of the earlier wires. Work backwards
in topological order, independently opening each requested gate with
probability $\theta$. When open, replace it by its parents, retaining
duplicates only once. Otherwise discard it. Iterating the inequality
bounds the output information by $H(B)$ times the probability of
reaching the changed input. The preceding association proof bounds
this probability by the same recursion with $\theta$ in place of
$b$. It tends to zero also at $k\theta=1$. The two conditional laws
then approach one another in TV by Pinsker's inequality applied to
each law and their midpoint. Use \eqref{eq:deep}.

For $m=k=3$, this excludes the interval
$[(17-\sqrt{73})/27,(17+\sqrt{73})/27]$. Theorem~\ref{th:formula}
improves the lower endpoint for formulas to $\crit$.
Appendix~\ref{sec:certificate} gives a finite construction throughout
$[0.9961,1]$. The intervening range above $(17+\sqrt{73})/27$
and below $0.9961$ is left open by these arguments.

\section{An obstruction from one shared wire}\label{sec:reuse}
Shared outputs destroy conditional independence. We show that this
changes the attainable experiments even at depth three. In this
section set $m=3,k=2,\eps=1/10$, so $\lambda=1/20$ and $a=17/20$.
Number labels $0,1,2$.

\begin{proposition}\label{prop:reuse}
There is a six-gate circuit whose likelihood contrast exceeds the
maximum for trees of the same depth. Among circuits of three strictly
consecutive layers with deterministic primary assignments and a
single output, the maximum TV is still $D_3$, but no attainable pair
dominates all others by stochastic postprocessing.
\end{proposition}

\begin{proof}
For trees, \eqref{eq:rec} gives
\[
 D_3=\frac{931549017}{1280000000},\qquad
 b_3=\frac{D_3}{A_3}=\frac{44359477}{52286763}.
\]
Make three independent noisy copies $X,Y,Z$ of one input taking values
zero or one. Each has conditional laws $P^+=(18,1,1)/20$ and
$P^-=(1,18,1)/20$. Next compute noisy $U=F(X,Y)$ and $V=G(X,Z)$,
where the intended tables in label order are
\[
 F=\begin{pmatrix}2&0&2\\0&0&0\\2&0&0\end{pmatrix},\qquad
 G=\begin{pmatrix}0&2&0\\2&2&2\\0&2&2\end{pmatrix}.
\]
The noisy output gate intends zero for $U>V$, one otherwise.
Conditional on $X=i$ the branches are independent. If $P$ is the
first-layer law and $f_\# P$ its pushforward under a unary table $f$,
put $K_f(P)=\lambda\one+a f_\#P$. The probability of output zero is
\[
 \lambda+a\sum_i P_i\sum_{u>v} K_{F_i}(P)_u K_{G_i}(P)_v ,
\]
where $F_i,G_i$ denote the two row functions at $i$. Substituting $P^+$ and $P^-$ gives the probabilities
$p=22723843/32000000$ and $q=148077/2560000$. Hence
\[
 \frac{p-q}{p+q}=\frac{41745761}{49149611}>b_3,\qquad
 \TV=p-q<D_3 .
\]
This already disproves the tree comparison for circuits.

For the second assertion, prune unused ancestors. Gates in a layer
read only the preceding layer. Each first-layer pair is a relabeling
of $(P^+,P^-)$ or a constant pair. Repeated pins of a gate may be
identified. Disjoint ancestry gives a formula. Repeating one
second-layer output at the root gives at most $aD_2<D_3$.
If there are at most two distinct first-layer outputs, each of the
first two layers contracts TV by at most
\[
 c=\TV((P^+)^{\otimes2},(P^-)^{\otimes2})=a(1+\lambda).
\]
Indeed this bounds all pairwise row distances, by considering changes
in two, one or zero intended labels. Convexity, or a maximal coupling
of the incoming laws, gives the contraction. Thus TV is at most
$ac^2<D_3$.

The remaining case uses three distinct first-layer outputs with one
shared. For the upper bound we may take all three pairs canonical,
absorbing permutations into the next tables. A constant pair can be
simulated by an independent draw common to both hypotheses, used at
every reading of that wire. Fixing such draws and using convexity
suffices. For a fixed residual root event $T\subseteq\{0,1,2\}^2$
the two row functions can be chosen independently at each shared
value $i$. The exact optimum is therefore
\[
 a\max_T\sum_{i=0}^2\max_{f,g}
 \left[P_i^+(K_f(P^+)\otimes K_g(P^+))(T)
      -P_i^-(K_f(P^-)\otimes K_g(P^-))(T)\right].
\]
The event is the same at all three shared values. For completeness
the finite arithmetic is as follows. Put $w^\pm=20P^\pm$ and
$B^\pm_f(j)=20+17\sum_{l:f(l)=j}w^\pm_l$. For each of the $2^9$
masks $t_{uv}$ and each $i$ take the largest of the $27^2$ integers
\[
 \sum_{u,v}t_{uv}
 (w_i^+B^+_f(u)B^+_g(v)-w_i^-B^-_f(u)B^-_g(v)),
\]
using all triples of values in $\{0,1,2\}$ for each of $f,g$.
The maximum over masks of the sum of the three maxima is
$2730761$. Multiplication by $17/(20^2\,400^2)$ gives
$46422937/64000000<D_3$.
Thus only a formula can attain $D_3$ in this class, and every such
pair has contrast at most $b_3$. The six-gate example excludes a
greatest attainable pair.
\end{proof}

The finite separation concerns an order on experiments. It gives
no improvement in the asymptotic threshold for conventional noise
with unrestricted reuse. That question remains separate.

\appendix
\section{An explicit interval near full error}\label{sec:certificate}
This appendix gives a finite arithmetic certificate for the
three-input, three-symbol case. It is independent of the proofs
of the four introductory theorems.

\begin{proposition}\label{prop:interval}
For $m=k=3$ throughout $0.9961\le\eps\le1$, formulas achieve success
at least $1/3+0.0002$ and a lead over each rival of at least
$0.000002$.
\end{proposition}

\begin{proof}
Put $r=1-\eps\in[0,0.0039]$, $b=(1-3r)/2$. As in
Theorem~\ref{th:wrong}, a gate reports an event of probability $p$
by intending a nonmarker on the event and the marker otherwise.
The observed marker probability is $K_r(p)=r+bp$. With independent
input probabilities $x,y,z$, OR and majority reports give
\[
 O(x,y,z)=K_r(1-(1-x)(1-y)(1-z)),\quad
 M(x,y,z)=K_r(xy+xz+yz-2xyz).
\]
Both functions are increasing in their three arguments. Let $O_j(p)$
apply $j$ full levels of ternary OR to fresh copies, with $O_0(p)=p$.
Write $V_t(p)$ for a depth-four OR tree in which the first $t$ of the
81 leaves, in left-to-right order, are each replaced by a single OR
of three fresh copies. Put
\begin{align*}
 F_t(p)&=M(O_4(p),O_4(p),V_t(p)) && (0\le t\le81),\\
 F_{-1}(p)&=M(O_4(p),O_5(p),O_5(p)),& R&=F_t^{500}.
\end{align*}
The power denotes composition, with independent copies at every use.

Use three independent chains of 40 noisy projections from constants.
Each ending law is within $2^{-40}$ of uniform in TV. Test whether
the resulting triple is in a fixed set of $c$ of the 27 possibilities
and report the event. The marker probability $C_c$ lies in the image
under $K_r$ of
$[c/27-3\cdot2^{-40},c/27+3\cdot2^{-40}]\cap[0,1]$.
For given $n,c$ let
\[
 G_c(p,q)=M(O_n(p),O_n(q),C_c).
\]
Use $c_\wedge$ for AND and $c_\vee$ for OR, followed in both cases
by $R$. A literal is a report of a primary test followed by $R$.

\begin{table}[htbp]
\caption{Parameters of the interval certificate. Read down the left
half and then the right. Each $e$ is a right endpoint in units of
$10^{-9}$. The first left endpoint is zero and subsequent ones are
the preceding right endpoints. Both endpoints are included.}
\label{tab:interval}
\centering\small
\begin{tabular}{@{}rrrrr@{\qquad}rrrrr@{}}\hline
$e$ & $t$ & $n$ & $c_\wedge$ & $c_\vee$ &
$e$ & $t$ & $n$ & $c_\wedge$ & $c_\vee$\\\hline

975000 & -1 & 5 & 2 & 20 & 3473437 & 12 & 4 & 7 & 16\\
1462500 & -1 & 4 & 0 & 14 & 3534375 & 12 & 4 & 6 & 14\\
1950000 & 81 & 5 & 4 & 19 & 3595312 & 9 & 3 & 11 & 21\\
2437500 & 54 & 5 & 6 & 20 & 3656250 & 6 & 4 & 8 & 16\\
2681250 & 54 & 4 & 5 & 16 & 3717187 & 6 & 4 & 6 & 13\\
2925000 & 36 & 4 & 7 & 19 & 3778125 & 3 & 4 & 7 & 14\\
3046875 & 27 & 5 & 4 & 14 & 3808593 & 1 & 3 & 12 & 21\\
3168750 & 27 & 4 & 6 & 16 & 3839062 & 1 & 4 & 6 & 13\\
3290625 & 18 & 5 & 5 & 13 & 3869531 & 0 & 3 & 11 & 19\\
3412500 & 12 & 5 & 7 & 15 & 3900000 & 0 & 4 & 5 & 11\\
\hline
\end{tabular}
\end{table}

Here are full details of the arithmetic for Table~\ref{tab:interval}.
A subscript $-$ or $+$ on a computation denotes lower or upper
evaluation over the row. Use grid spacing $10^{-18}$. For each gate,
evaluate its event probability exactly at the incoming bounds and
round down for lower evaluations, up for upper ones. Apply $K_r$
to that grid value at both endpoints of the row and take the smaller
or larger value respectively, again rounding outwards. Apply the same
two roundings to the event defining $C_c$. This is valid because
$K_r$ is increasing in $p$ and affine in $r$ for fixed $p$.
At a leaf use the supplied grid value. These instructions also define
$R_-,R_+$, propagating each bound for all 500 blocks.

For each row with right endpoint $r_1=e\,10^{-9}$, set $s=10^{-5}$
and compute the following numbers,
\begin{align*}
 L&=\max(0,R_-(0)-s),& U&=R_+(0)+s,\\
 H&=R_-(1/2)-s,& J&=\min(1/2,R_+(1/2)+s),\\
 x&=\max\{r_1,G_{c_\wedge,+}(U,J),G_{c_\vee,+}(U,U)\},\\
 y&=\min\{(1-r_1)/2,G_{c_\wedge,-}(H,H),G_{c_\vee,-}(H,L)\}.
\end{align*}
The last two quantities bound the raw false probability from above
and the raw true probability from below by monotonicity. Integer
evaluation for the 20 rows gives, in each row,
\[
 0\le L\le U<H\le J\le1/2,\qquad R_+(x)\le U,\qquad R_-(y)\ge H.
\]
Together with $L\le R_-(0)$ and $R_+(1/2)\le J$ these inequalities
preserve the codes $[L,U]$ and $[H,J]$ at every logical depth.

For the output use pairs of marker indicators
$([f=1],\text{false})$ and $([f=2],[f=3])$. For each pair $(X,Y)$
intend the sign $-\sgn(X-Y)$ on the three physical labels. Its observed
mean is $b(\Prob(X=1)-\Prob(Y=1))$. Apply the register rule of
Section~\ref{sec:coding} on $(1,3)$ and $(2,3)$ in that order, now
following each noisy update by a noisy identity. The two channels
scale deviations by $b^2$.

For a reference calculation start uniformly and make the two false
probabilities in the inactive comparison equal by changing one of
them. The final target excess is at least $b^5(H-U)/3$, and every
rival is at or below baseline. Returning to the actual inactive
comparison costs at most $b^3(U-L)$ in TV, by contraction at the
sign gate and the two register channels. Initialization by 40
projections costs at most $2^{-40}$. Set
\[
 E=\left(\frac{1-3r_1}{2}\right)^5\frac{H-U}{3},
 \qquad W=(U-L)/8+2^{-40}.
\]
Over the same 20 rows the minima of $E-W$ and $E-2W$ exceed
$0.0002047$ and $0.00000244$, respectively. These give the asserted
success and pairwise margins. This construction establishes existence
with very large replication cost.
\end{proof}

\section*{Formal verification}
A separate Lean~4 development verifies the comparison and its
attainment, including row perturbations. It verifies the scalar
transition for arbitrary fan-in via Section~\ref{sec:walk}, both
quadratic cases, the sharp fixed-point distance for positive
perturbations and the obstruction to computing sums at and above
the conventional threshold. The formal model assumes positive gain.
It also covers auxiliary arguments for balanced inputs, the NAND
sign inequalities and the ideal register update. The complete
achievability proof, the rate and sensitivity asymptotics, and the
results above the uniform-output point and for shared wires rely
on the mathematical arguments given here.
The finite enumerations in Propositions~\ref{prop:reuse}
and~\ref{prop:interval} use integer arithmetic. The introductory
theorems do not depend on these enumerations.

\section*{Disclosure of AI use}
Astra 6.3 in ChatGPT was used in formulating the results, developing
and reviewing the proofs, searching for counterexamples and relevant
literature, preparing the Lean formalization and computational checks,
and drafting and revising the manuscript.

\end{document}